\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=24mm,right=24mm,top=25mm,bottom=23mm,headheight=23pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,graphicx,xcolor,fancyhdr,titlesec}
\usepackage{newtxtext,newtxmath}
\definecolor{ink}{HTML}{132D44}
\definecolor{sea}{HTML}{076D6B}
\definecolor{mute}{HTML}{465D71}
\definecolor{pale}{HTML}{ECF5F4}
\usepackage[unicode,colorlinks=true,allcolors=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Peaks of independent set sequences across the tree uniqueness threshold},pdfauthor={Mingzhe Sheng},bookmarksnumbered=false,hypertexnames=false}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height 0.6pt\hfill}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.7em}{}
\titlespacing*{\section}{0pt}{7pt}{8pt}
\newcommand{\lead}[1]{\par\textbf{\color{sea}#1}\enspace}

\newcommand{\refentry}[2]{\par\hangindent=5.1em\hangafter=1\makebox[5.1em][l]{\bfseries\color{sea}#1}#2\par}

\usepackage{microtype}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
{\color{ink}\bfseries\fontsize{21}{25}\selectfont
Peaks of independent set sequences\\across the tree uniqueness threshold\par}
\medskip
{\large\bfseries Mingzhe Sheng\par}
{\small\color{mute}20 December 2026 \enspace$\cdot$\enspace Primarily AI-generated preprint\par}
\bigskip
\lead{Abstract.} Let $a_j$ count independent sets of size $j$ in a graph. For fixed $d\ge 3$ and activity $\lambda>(d-1)^{d-1}/(d-2)^d$, we prove that the minimum number of vertices in a connected simple $d$-regular bipartite graph for which $(a_j\lambda^j)$ has $s$ peaks separated by valleys of depth factor $K$ is $\Theta_{d,\lambda}(s^2\log K)$ for $s,K\ge 2$. We also construct bipartite expanders with two size windows of positive mass separated by a linear distance. Below the threshold, every sufficiently large graph of maximum degree at most $d$ has a unimodal weighted sequence. At $\lambda=1$ the degree transition is therefore between five and six. We give an explicit 38-regular counterexample to unimodality on 271,804 vertices and prove the existence of a 21-regular example on 73,440 vertices. We leave the critical activity open.

\lead{Guide to the proof.} Part I constructs many peaks at every strictly supercritical activity and proves a matching lower bound on the order. Part II localizes weak local maxima and proves unimodality on the other side of the threshold. Parts III and IV give finite certificates at activity one. Section and equation numbers restart in each part.

{\small\color{mute}\textbf{Provenance.} The submitting contributor directed the research project and requested successive rounds of review and revision. OpenAI Codex agents developed the mathematical arguments, wrote the manuscript and performed internal reviews. Python scripts check finite identities and examples. They do not certify the asymptotic arguments. No formal verification or external peer review is claimed.\par}
\bigskip
{\large\bfseries\color{ink}Contents\par}
\setcounter{tocdepth}{0}
\makeatletter\@starttoc{toc}\makeatother
\medskip
{\small\color{mute}Supplementary material. Run the four scripts from the \texttt{anc/} directory with Python 3.11 or later, leaving assertions enabled. The two finite certificates use integer arithmetic. The explicit graph can be exported with \texttt{python stream\_graph.py --edges}.\par}
\setcounter{tocdepth}{2}
\newcommand{\division}[3]{\clearpage\phantomsection\addcontentsline{toc}{part}{#1. #2}\setcounter{section}{0}\setcounter{equation}{0}\fancyhead[L]{\footnotesize\sffamily\color{mute}#3}\noindent{\sffamily\small\bfseries\color{sea}#1\par}\smallskip{\Large\bfseries\color{ink}#2\par}\medskip}
\division{Part I}{Optimal-order multimodality above the threshold}{I \enspace / \enspace SUPERCRITICAL ACTIVITIES}
\section{Result}

Let $a_j(G)$ count independent $j$-sets, $P_G(z)=\sum_j a_j z^j$, $w_j=a_j\lambda^j$, and $X$ have law $w_j/P_G(\lambda)$. We use only the positive support. A sequence has $s$ peaks of depth $K$ if there are
\[
u_1<v_1<u_2<\cdots<v_{s-1}<u_s,\qquad
K w_{v_i}\le \min(w_{u_i},w_{u_{i+1}}).
\]
This allows flat maxima and additional peaks.

\textbf{Theorem.} Fix an integer $d\ge3$, set $k=d-1$, and suppose
\[
\lambda>\lambda_c(d)=k^k/(k-1)^{k+1}.
\]
Then the following statements hold.

\par\noindent\textbf{1.}\enspace Among connected simple $d$-regular bipartite graphs, the minimum order for $s\ge2$ peaks of depth $K\ge2$ in $(w_j)$ is $\Theta_{d,\lambda}(s^2\log K)$. The lower bound holds for all graphs of maximum degree at most $d$.
\par\noindent\textbf{2.}\enspace There are connected simple $d$-regular bipartite \textbf{expanders} of unbounded order $n$ with two windows of width $O(\sqrt n)$, separated by $\Omega(n)$, each of probability bounded below by a positive constant. An intervening interval of length $\Omega(n)$ has probability $e^{-\Omega(n)}$ or less. On these graphs $\operatorname{Var}X=\Theta(n^2)$, every mode has distance $\Omega(n)$ from the mean and the closest zero of $P_G$ to $\lambda$ has distance $\Theta(1/n)$.

All implicit constants can depend on $d,\lambda$. At $\lambda=1$ this supplies regular examples for every $d\ge6$. The main change is the quantifier \textbf{every} real activity above the tree threshold, including $d=3$ and $d=4$. Part II gives eventual unimodality below the same threshold for all graphs of maximum degree at most $d$. No assertion of eventual unimodality at equality is used or proved here. The expansion assertion concerns the two-window family.

The issue with arbitrary $\lambda$ is already visible for a transcendental value. Equality of two integer polynomials there forces the same derivatives. We arrange equality of two \textbf{limiting pressures} using successively less frequent choices of auxiliary graph, while keeping their size derivatives apart. All graphs used at a finite stage are unweighted. The only activity in the final measure is $\lambda$.

\subsection*{Sources and scope}

Our use of approximate fields with different responses is related to \href{https://doi.org/10.4230/LIPIcs.ICALP.2022.63}{Galanis, Štefankovič and Vigoda, Theorem 19}. We give the required closure construction with regular bipartite degrees below. The deterministic partition-function comparison is \href{https://arxiv.org/pdf/1202.6035}{Ruozzi, Corollary 4.2}. We combine two opposed tilts with selection by a matching average. For historical context see \href{https://arxiv.org/abs/1301.1752}{Bhattacharyya and Kahn}, \href{https://arxiv.org/abs/1110.3760}{Galvin} and \href{https://evidencepress.org/releases/bounded-degree-domination-peaks/}{Evidence Press, project 3}. The unweighted independent-set lower bound of order $s^2\log K$ is already covered by \href{https://evidencepress.org/releases/bounded-degree-domination-peaks/}{Evidence Press, Theorem 2.1 and Corollaries 2.4--2.5}. The matching upper construction in that work concerns dominating sets. In \S{}9 we give a separate bound with explicit dependence on activity, including $\lambda<1$. For the difficulty of exact field matching see \href{https://arxiv.org/pdf/2004.09238\#page=6}{Galanis, Štefankovič and Vigoda, discussion following Theorem 12}. Their \href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol229-icalp2022/LIPIcs.ICALP.2022.63/LIPIcs.ICALP.2022.63.pdf\#page=15}{ICALP 2022, Theorem 19} supplies a precedent for nearby fields with separated responses. Here we must additionally fill all degree constraints in a bipartite two-terminal construction and maintain both phases along every prefix. The threshold is strict throughout and all constants are for fixed $d,\lambda$.

\section{A reference calculation}

Let $h(p)=-p\log p-(1-p)\log(1-p)$ with $0\log0=0$. On $p,r\ge0,\ p+r\le1$ put
\[
 J(p,r)=(1-p)\log(1-p)+(1-r)\log(1-r)-(1-p-r)\log(1-p-r),
\]
\[
 F(p,r)=h(p)+h(r)+(p+r)\log\lambda+dJ(p,r).
\]
Here $J$ is the edge entropy less the two one-site entropies when the edge occupations have means $p,r$ and cannot both be 1.

\textbf{Lemma 1.} The maximum $M$ of $F$ occurs at precisely two points $(p_+,p_-),(p_-,p_+)$ with $p_+>p_-$, both interior with negative definite Hessian. Write $\mathcal S$ for this pair. Then $M-F\ge c\,\mathrm{dist}(\cdot,\mathcal S)^2$ on the triangle.

\emph{Proof.} At an open coordinate side adding a small positive missing coordinate increases the entropy by a term of order $-\epsilon\log\epsilon$. On the open sloping side decreasing one coordinate gives the same gain from $J$. The vertices can be improved on the coordinate sides. In the interior set
\[
 u=(1-p-r)/(1-p),\qquad v=(1-p-r)/(1-r).
\]
These coordinates give a diffeomorphism onto $(0,1)^2$, since $p=u(1-v)/(u+v-uv)$ and $r=v(1-u)/(u+v-uv)$. Stationarity is
\[
 v=T(u),\quad u=T(v),\qquad T(u)=1/(1+\lambda u^k).
\]
Indeed $F_p=\log(\lambda u^k v/(1-v))$ and similarly for $F_r$. The unique fixed point $u_*$ of $T$ has $|T'(u_*)|=k(1-u_*)>1$ by the assumed threshold. Thus $T\circ T-\mathrm{id}$ changes from negative to positive at $u_*$ and has opposite endpoint signs, positive at 0 and negative at 1.

There are exactly three zeros, all simple. The Schwarzian $Sf=f'''/f'-3(f''/f')^2/2$ gives $ST=-(k^2-1)/(2u^2)$ and $S(T\circ T)=(ST\circ T)(T')^2+ST<0$. For an increasing map $f$ this strict negativity means $(1/\sqrt{f'})''>0$. Three distinct points with $f'=1$ are impossible. Rolle's theorem rules out both a fourth fixed point and any tangency among three. At the two outer fixed points $(T\circ T)'<1$. The gradient equations have independent differentials at each solution by simplicity. The central one has positive second variation along $(du,dv)=(1,-1)$ since $dp>0, dr<0$, and $dF_p$ has the sign of $dv-T'(u)du$, with the reverse sign for $dF_r$ there. Compactness and symmetry give the two maxima. Nonsingularity and compactness give the last assertion. $\square$

We shall also use the decreasing map
\[
 x\mapsto f(kx),\qquad f(t)=\log(1+\lambda e^{-t}).
\]
It is conjugate to $T$ under $u=e^{-x}$. Denote its stable two-cycle by $l<h_0$ and its unstable fixed point by $x_*$. Here and below, stability means the derivative of the second iterate at either cycle point has modulus less than one.

\section{Regular auxiliary graphs with prescribed limiting fields}

Two exposed vertices on opposite sides can each spend one degree on a private auxiliary graph. Its contribution $A_{ij}(z)$ for prescribed occupancies $i,j$ at those vertices excludes their own activities. Normalize by $A_{00}(z)$, keeping the scalar separately. The entries at positive $z$ are positive. They satisfy
\[
 A_{00}A_{11}\le A_{01}A_{10}.
\]
Indeed complement the bits of one bipartition class. Edge factors now forbid an off-diagonal state, so the products are log-supermodular. Summation preserves log-supermodularity. For completeness, for a positive function the pairwise inequalities suffice by telescoping discrete first differences. To sum out one binary coordinate, let the two slices on another pair be $a_{ij},b_{ij}$. Each is log-supermodular and $b_{ij}/a_{ij}$ increases in both coordinates. These facts give
$a_{00}b_{11}\ge\max(a_{01}b_{10},a_{10}b_{01})$, and
$(a_{00}b_{11})(b_{00}a_{11})\ge(a_{01}b_{10})(a_{10}b_{01})$.
Consequently the needed cross-term sum inequality holds. Taking positive limits covers the forbidden states. Undoing complementation reverses the displayed determinant sign.

A dot denotes differentiation in $\tau=\log(z/\lambda)$ at zero. We use the term \emph{first jet} for a value together with its first derivative, here taken for normalized matrix entries at zero. Define
\[
 A(x,y)_{ij}=\exp(-ix-jy).
\]

\textbf{Lemma 2.} With finite simple bipartite auxiliary graphs, consuming one degree at each exposed vertex and of degree $d$ at every added vertex, the following limits are possible.

\par\noindent\textbullet\enspace On $[l,h_0]$ there is a continuous function $Y$ such that for every $x,y$ in the interval the matrix $A(x,y)$ is attainable in the limit with log derivatives $-iY(x)-jY(y)$.
\par\noindent\textbullet\enspace At some interior $x_0$ the symmetric value $A(x_0,x_0)$ is attainable in the limit with log derivatives $-iY_1-jY_2$ and $Y_1\ne Y_2$.

Each added component touches at least one exposed vertex. Only finitely many fixed approximants will be required in the theorem.

\emph{Proof.} An ordinary piece is $K_{d,d}$ minus one edge, with the two endpoints available. A chain joins consecutive pieces by one edge using the available degrees. Its two outer ends can each attach by one edge to an external vertex of compatible color. Write
\[
 B=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad
 P(z)=\begin{pmatrix}2a-1&za\\za&z^2\end{pmatrix},\qquad a=(1+z)^k.
\]
The unnormalized chain between external vertices, of length $m$ pieces, has matrix $(BP)^mB$. The positive matrix $BP$ has a simple larger eigenvalue in modulus. Normalization gives convergence to a positive symmetric rank-one matrix, including first derivatives on a small real neighborhood of $\lambda$. This follows directly by the two eigenvalue decomposition, the smaller ratio and its differentiated powers tending to zero. Write the limiting matrix as $A(b,b)$.

The cavity odds $R=e^b-1$ of the near terminal solve
\[
 R=\frac{\lambda a+\lambda^2/(1+R)}
          {2a-1+\lambda a/(1+R)}
 \quad (z=\lambda).
\]
This follows by weighting the far terminal by $1/(1+R)$ when occupied. The quadratic has a unique positive root. At $R=e^{x_*}-1$ put $y=1+R$, so $\lambda=R y^k$. The numerator minus $R$ times the denominator, multiplied by $y$, is
\[
 R y\{a(y^{k-1}-2)+1+R y^{2k-1}\}>0.
\]
Indeed $y>k/(k-1)$ and $(k/(k-1))^{k-1}\ge2$. Thus $b\ne x_*$.

We may now use independent rooted trees as limiting attachments on the two sides. Every nonterminal tree vertex has $k$ child sockets after the parent edge. Any unused socket can receive the message $b$ from a long chain. To see the degree bookkeeping, include the two initial external sockets and count unfilled sockets separately by color. Their difference is always a multiple of $d$, since introducing a vertex at a socket changes the difference by $\pm d$. Add auxiliary vertices of degree $d$ on the deficient side with $d$ open sockets each until balanced. Pair opposite sockets by private long chains. Use a separate chain per pair even when the same two vertices occur repeatedly. This produces a simple graph. Any components disjoint from both external vertices may be discarded. In the limit of long chains the normalized weights at their ends factor, also to first order. Thus every fixed pair of finite, independently chosen socket trees is realizable as a limit.

A vertex with incoming messages $x_i$ sends $x=f(\sum_i x_i)$. Its derivative obeys
\[
 \dot x=(1-e^{-x})(1-\textstyle\sum_i\dot x_i).
\]
Iteration with all children equal starting at $b$ approaches the two-cycle in alternating order by monotonicity of the second iterate and Lemma 1. The derivatives approach the cycle derivatives too, since the second iterate is a strict contraction near either cycle point, and its inhomogeneous derivative recursion converges there. For example subtract the derivative of the limiting fixed point of the second iterate and use an eventual contraction factor less than one with an error tending to zero.

For $0\le j<k$ allow one variable child $x$ and other children $j$ copies of $h_0$ and $k-1-j$ copies of $l$. The maps
\[
 g_j(x)=f(x+jh_0+(k-1-j)l)
\]
tile $[l,h_0]$ by their image intervals, with adjacent intervals meeting at endpoints. They contract with constant at most $\lambda/(1+\lambda)<1$. On the continuous functions with prescribed cycle derivatives at the endpoints the rule
\[
 (\mathcal L Y)(g_j(x))=(1-e^{-g_j(x)})(1-Y(x)-j\dot h_0-(k-1-j)\dot l)
\]
is a contraction in the supremum norm. The rule agrees at the seams because the same endpoint children occur, and preserves the prescribed endpoints. Its fixed function $Y$ gives attainable jets. Indeed follow any inverse itinerary for $m$ steps and replace the final variable input by a cycle endpoint. The resulting value and derivative are attainable limits by finite tree operations and repeated approximation. Their relation is exactly $Y$ at that value, and the values differ from the target by at most $(h_0-l)(\lambda/(1+\lambda))^m$. Continuity finishes the first part.

The function $Y$ cannot be affine. Otherwise $Y(x)=A x+C$ would imply, over the entire nontrivial interval,
\[
 A x+C=(1-e^{-x})\{1-kC-A\log(\lambda/(e^x-1))\}.
\]
Real analyticity extends this to $x>0$. Letting $x$ decrease to zero gives $C=0$. Dividing by $x$ then forces $A=0$ by the logarithmic term, which is impossible. Thus some interior $a_1,a_2$ violate midpoint affinity. For the first two children take either $a_1,a_2$ or two copies of their mean, with the other $k-2$ children fixed at $l$. The two resulting messages have identical interior value $x_0$ and different derivatives. Use them on opposite sides. $\square$

\section{The factor before adding the matchings}

Choose a large fixed $H\ge1$ and let $L=k^H$. Start with a pair of complete rooted $k$-ary trees of height $H$. Call the leaves of the first and second trees left and right leaves. Color them on opposite sides of the bipartition. At each step there is a pair of current roots on opposite sides, each with one parent socket unused. Root labels 1 and 2 always follow the descendants, regardless of the current bipartition colors.

A \textbf{unary step} adds two new parents, each adjacent to its own old root. Spend $k-1$ sockets at each parent on $k-1$ private auxiliary graphs between the new parents, one socket apiece per graph, leaving one parent socket open. A \textbf{binary step} takes two identical copies of the current construction. The two new parents each join both corresponding old roots. Spend $k-2$ sockets on each parent analogously. The default auxiliary graph is one ordinary piece. In a marked unary step exactly one default auxiliary graph is replaced by a chosen matrix from Lemma 2, or a positive matrix under consideration in a limiting or interpolation argument.

Use the following order.

\par\noindent\textbf{1.}\enspace Perform one marked unary step, called the initial step.
\par\noindent\textbf{2.}\enspace Repeat $m$ stages. Each consists of one binary step, then $b_0$ default unary steps, then one marked unary step. The choice at the last step of stage $j$ is the $j$th letter of a word.
\par\noindent\textbf{3.}\enspace Close by a single edge between the last two roots.

The resulting factor $D_m$ has $N=L2^m$ leaves on each side. A step from an earlier stage is copied in every later doubling. The automorphisms permuting children simultaneously on the two sides and the permutations within the initial trees act transitively on each side's leaves. With finite graph choices from a fixed finite collection the order is $\Theta(N)$ and all degrees are $d$ except at leaves, where the degree is one. Both trees are joined at the top, and the factor is connected. We will add $k$ uniform independent perfect matchings between the two leaf sets in \S{}7.

\subsection*{4.1 Pressures}

In the factor give each leaf activity $\lambda e^{\tau+t_i}$ on side $i=1,2$, and every other vertex activity $z=\lambda e^\tau$. Write $W_m(t,\tau)$ for the factor partition function. We first divide out every auxiliary matrix's $00$ entry, a scalar independent of $t$. Use
\[
 A_m(t,\tau)=N^{-1}\log W_m(t,\tau),\qquad
 B_m(p,r;\tau)=\inf_{t\in\mathbb R^2}\big(A_m(t,\tau)-p t_1-r t_2\big),
\]
\[
 \Phi_m(p,r;\tau)=B_m(p,r;\tau)+kJ(p,r).
\]
At $\tau=0$ suppress that argument. Restoring the scalars later just adds a constant to both phase heights and a common size shift. The variational domain of $\Phi_m$ is the triangle from Lemma 1.

For fixed finite $m$ every pair of leaf counts is possible. On the interior of the square the infimum is attained at the unique tilt with mean leaf fractions $(p,r)$. In fact the log Hessian is the positive definite count covariance divided by $N$, and coercivity follows from the four corner configurations. The infimum is also the maximum entropy plus expected log untilted weight per $N$ subject to the two means. This is Gibbs' inequality, with equality at the tilt. At a boundary restrict to the appropriate face and send the perpendicular field to infinity with the appropriate sign. Continuity follows by compactness and by mixing a boundary optimizer with distributions on corners in proportions tending to zero to realize nearby means. For a fixed interior mean the tilted law gives that mean at \textbf{each} leaf on the corresponding side, by transitivity.

\subsection*{4.2 A uniform comparison near the two phases}

For reference close the two original trees immediately by an edge, with no additional steps. Denote the corresponding functional by $\Phi^{\rm ref}$ at zero. It satisfies
\[
 \Phi^{\rm ref}(p,r)\ \le\ c_H M-\frac{k}{d}\big(M-F(p,r)\big),\qquad
 c_H=\frac{|V_{\rm ref}|}{2L},                                      \tag{1}
\]
with equality at both points of $\mathcal S$.

To prove this use the optimal tilted law, or a symmetrized entropy optimizer on the boundary. On a tree the joint entropy is at most the sum of vertex entropies plus the edge terms $J$, by the chain rule conditioning each vertex on its parent. Equality holds for a Markov tree law. Include the $kL$ formal matching edges with marginals $p,r$, contributing the additional $kLJ$. Every vertex now has degree $d$. Hence the expression multiplied by $L$ is bounded by the sum over edges of $F(p_v,p_w)/d$, where $p_v$ are the one-site means. Bounding the tree terms by $M/d$ gives (1). At either maximizing pair, assign the two means by bipartition class to the entire tree and use the compatible Markov law with edge probabilities $1-p-r,p,r,0$. Every edge then achieves $M$. This proves equality and supplies the maximizing leaf law.

At these two points the reference leaf tilts are
\[
 t_1=k\log u,\qquad t_2=k\log v.                                    \tag{2}
\]
Indeed the stationary equations for $\Phi^{\rm ref}$ are $t=k\nabla J$. At (2) the two initial messages $\log(1+\lambda e^{t_i})$ are the two stable cycle points from \S{}2, since $v=T(u)$ and $u=T(v)$. In particular the first tilt at the point $p>r$ is strictly larger than at the reflected point, and the opposite holds for the second tilt.

Here are details about uniformity in $H,m$ that allow perturbation of (1). They also control all the size estimates later. Initially restrict marked matrices at $\tau=0$ to a fixed compact set of positive normalized matrices containing the required limits and small perturbations, with entries bounded above and below. The inequality on their determinants is used for ordering, not for these analytic estimates.

\par\noindent\textbullet\enspace For each single tree below the initial step, set $x_0=\log(1+\lambda e^{t_i+\tau})$ and $x_{a+1}=\log(1+z e^{-kx_a})$. The free log partition function per leaf is $\sum_{a=0}^H k^{-a}x_a$ by splitting according to the root. The normalized root probabilities are $e^{-x_H},1-e^{-x_H}$. In small fixed tilt neighborhoods of (2) and a small neighborhood of $\tau=0$, all derivatives through order three are bounded independently of $H$. Indeed the second iterate maps small closed intervals about the cycle points strictly into themselves with derivative bounded away from one in modulus. The chain rule for each derivative in increasing order gives an affine bound with that contraction coefficient and bounded lower terms. The remaining single iterate and the geometric sum preserve the bounds.
\par\noindent\textbullet\enspace Keep the \textbf{normalized four-state root law} $q$ of the current pair with no closing edge. If $a=1$ or $2$ children per side feed a new pair, its unnormalized weights are
\[
 R_{ij}=D_{ij}\big((B q B)_{ij}\big)^a,\qquad
 D_{ij}=z^{i+j}\prod_{\text{attachments}} A_{ij}.
                                                                    \tag{3}
\]
Here $q$ is viewed as a two-by-two array and each attachment is normalized. The new law is $R/\sum R$, and $\log\sum R$ is added to $a$ times the previous log partition function. The closing edge adds $\log(1-q_{11})$. On the probability simplex the normalizer is bounded above and below since $(BqB)_{00}=1$. Every output has $q_{00}\ge c>0$, so closing also costs a bounded amount. All fixed step maps have bounded derivatives on this compact domain.
\par\noindent\textbullet\enspace Choose $b_0$ so large that a whole stage contracts the incoming law in Euclidean norm with derivative norm at most $1/2$, uniformly over the marked matrix. In fact the default unary step is the action of a fixed nonnegative matrix on four entries followed by normalization. Its square has all entries positive, by passage through state $00$. By Perron decomposition the derivatives in $q$ of its normalized $b_0$th power tend uniformly to zero on the simplex. To see this divide the matrix powers by their Perron eigenvalue to that power. They converge to a positive rank-one matrix and the denominator of the normalized action stays uniformly positive. Its limiting action is constant. The other two steps have bounded derivatives. Fix $b_0$ at $\tau=0$. For any subsequent finite collection of realizations the contraction remains strict in a possibly smaller real neighborhood in $\tau$.
\par\noindent\textbullet\enspace Consequently all normalized states and step log normalizers near (2) have bounded derivatives through order three in the leaf tilts. With a fixed finite collection of actual auxiliary graphs this holds jointly in $(t,\tau)$ on a sufficiently small real neighborhood. This follows by the same chain-rule induction as for the initial trees. For formal jets at zero it holds for the first $\tau$ derivative with any bounded marked log derivatives. All these bounds are independent of $m$.

Each log normalizer above the initial trees contributes, per leaf on one side, with coefficient $1/L$ for the initial step and $1/(L2^j)$ at stage $j$. The closing cost has coefficient $1/N$. The reference closing cost is bounded even at arbitrary real $t$ since $H\ge1$ and the last root activities are bounded. We obtain
\[
 \sup_{t\in\mathbb R^2}|A_m(t,0)-A^{\rm ref}(t,0)|\le C/L,\qquad
 \|A_m-A^{\rm ref}\|_{C^2(t)}\le C/L                                \tag{4}
\]
where the second estimate is on the designated tilt neighborhoods at zero. Here $C$ is independent of $H,m$. Also, along any infinite word there is a limit pressure with tail $O(1/N)$ in value, and in derivatives through order two on the same neighborhoods, by summing the geometric tail. The finite closing cost is included in that error. Restoring the $00$ scalars for a fixed finite alphabet preserves the latter convergence to the correspondingly shifted limit.

The leaf tilt Hessians are uniformly bounded \textbf{below} by a positive multiple of the identity near (2). Condition on all nonleaves. Each free leaf is then an independent Bernoulli with parameter in a compact subinterval of $(0,1)$. Its parent is absent with probability bounded below, by the one-site rule with bounded activity. This proves the lower bound by conditional variance. It applies also to the reference and to the formal matrices, since the parents inside the initial trees have only ordinary incident edges.

These estimates imply the following precise local conclusions. On fixed small balls about $\mathcal S$, the inverse tilt maps exist uniformly for the reference and for all large $H$ for the new factors. Indeed on a closed tilt ball of radius $r_0$ about (2), strong convexity bounds the outward increase of the radial derivative by $c r_0$. For means within $c r_0/4$ of the reference center and with the gradient perturbation in (4) below $c r_0/4$, the minimum is interior. Inverse maps then differ by $O(1/L)$ by strong monotonicity. As $B''=-(A'')^{-1}$ at corresponding arguments, the bounded third derivatives give $C^2$ closeness of the two functionals on the mean balls. In value the same bound holds on the entire triangle by the first estimate of (4).

By (1) and Lemma 1 the reference Hessian at each center is bounded above by a fixed negative multiple of the identity. The derivative bounds allow the balls to be chosen so this holds throughout both balls with a smaller constant. Make them small enough also to preserve the strict ordering of the two leaf tilts in (2). Now fix $H$ sufficiently large. Uniformly in $m$ and the letters, there is a unique local maximizer in each of the balls, each interior, with a uniform negative Hessian bound there. All points outside the balls are below \textbf{both} maxima by a fixed positive gap. Indeed the boundary and exterior gaps in (1) dominate the perturbation, and strict concavity applies inside the balls. We use the signs $+,-$ for the balls with $p>r$ and $p<r$, respectively. Their heights are $M_m^+, M_m^-$, and their difference is $\Delta_m$.

\textbf{Prefix lemma (normalized pressures).} At $\tau=0$ allow arbitrary marked entries in the compact sets above, with bounded prescribed first log derivatives there. If two constructions agree through $J$ complete stages in entries and those derivatives, and both lengths are at least $J$, their normalized log pressures on the designated tilt neighborhoods differ by at most $C/(L2^J)$ in each of
\[
 A,\quad \nabla_t A,\quad \nabla_t^2 A,\quad
 \partial_\tau A,\quad \nabla_t\partial_\tau A.
\]
In this comparison the scalar factors of the attachments have been divided out. No bound on second activity derivatives of a sequence of increasingly large auxiliary graphs is assumed.

\emph{Proof.} Let $q_j$ be the four-entry probability vector after stage $j$. Along a normalized stage map the highest derivative of the input occurs linearly, multiplied by the state derivative of norm at most $1/2$ from \S{}4.2. For first derivatives in $t$ or $\tau$, the remaining term is bounded by compactness and the prescribed first log derivatives. For two tilt derivatives or one derivative of each kind, the extra terms involve only those first derivatives and bounded derivatives of (3). Thus at each order the bound satisfies $B_j\le B_{j-1}/2+C$, uniformly in the word. The finite steps inside a stage and the closing cost have the same bounded derivatives since the normalizers are separated from zero. The initial trees obey the bounds already proved. All contributions through the shared prefix cancel before closing. Sum $C/(L2^j)$ over $j>J$ and allow each of the two closing costs at most $C/(L2^J)$. This proves the lemma. The uniform inverse and strict-concavity bounds transfer the estimate first to the optimizing tilts and means, and then to their height derivatives by the envelope formula. Once a fixed finite alphabet of actual graphs is chosen, the omitted scalars satisfy the same summable bounds and the activity estimates hold in a common neighborhood. $\square$

Along a fixed infinite word the maximizers, heights and first $\tau$ derivatives of the heights converge with error $O(1/N)$. This follows from the corresponding geometric tails, the inverse and Hessian bounds and the envelope formula
\[
 \partial_\tau M_m^\pm=\partial_\tau A_m(t^\pm,\tau)
\]
at the optimizing tilts. Here all means and tilts are optimized with $\tau$ fixed. For the derivative statement one may restore the $00$ scalars. At zero they cancel in the difference in either convention.

\section{How changes at successive stages affect the two heights}

We compare the two tilted laws on the \textbf{factor alone}, at the two optimizing leaf tilts, at $\tau=0$. At this point the external matching constraints have entered only through $kJ$. Color the entire first leaf side black, complementing the occupation bits of the white class. Thus a larger transformed bit means occupied on black and absent on white. All reduced pair factors in \S{}4 are attractive in these coordinates by \S{}3. The two fields at the leaves for the plus optimizer are strictly larger in transformed coordinates than for the minus optimizer. The differences are bounded below by a fixed positive constant from the tilt neighborhoods. At other vertices the two laws have identical local weights.

\textbf{Lemma 3 (transmission of marginal differences).} The two laws admit a coupling with transformed bits ordered everywhere. If $d_v$ is the difference of the plus and minus expectations of a transformed bit, it is nonnegative. At every leaf it is at least a constant $c_0>0$. Along any ordinary exclusion edge $vw$ of the reduced factor, $d_w\ge c_1 d_v$ for some $c_1>0$ uniform in $m$ and all allowed choices of matrices.

\emph{Proof.} Use the same single-site updates and the same uniform random numbers. The conditional probability of transformed bit one is nondecreasing in every transformed neighbor, by the pair inequalities and the hard exclusions. A hard constraint at a site can only force absence in the original bits. Starting with both configurations empty and taking a limit gives an ordered coupling. Finite single-site dynamics are irreducible by deleting all occupied vertices and then inserting the target set, and have holding probability.

A single update can make a site absent in both configurations with probability bounded below uniformly in the surroundings. This uses bounded local ratios at the soft factors, bounded activities and bounded degrees. We may apply any fixed list of coupled site updates to an ordered coupling without changing either marginal law. At a leaf, first make its parent absent in both configurations, with probability bounded below. Updating the leaf then gives strictly different occupation probabilities separated uniformly by the tilt bounds. This proves the first positive lower bound.

For the edge $vw$, the probability of a discrepancy at $v$ in the ordered coupling is $d_v$. Leave $v$ untouched. Update every other hard neighbor of $w$ so that with conditional probability at least a fixed constant they are all absent in both copies. On this event, at $w$ one copy is forced absent and the other is free with conditional occupation probability bounded below. Updating $w$ proves the asserted inequality by order. $\square$

For the marked pair in stage $j$ let $D_j$ be the sum of its two $d_v$ values. Use $D_0$ for the initial marked pair. All copies at a given level have the same marginals. Ordinary edges transmit from the two earlier roots up the corresponding two paths of length $b_0+2$. Hence there are constants
\[
 D_0\ge c_H'>0,\qquad D_{j+1}\ge \gamma D_j,\qquad 0\le D_j\le2,      \tag{5}
\]
uniform in the word and its length. The first constant may depend on the now fixed $H$.

Let a dot temporarily denote a differentiable perturbation of the log entries at a single marked level $j$, copied everywhere at that level. Write $U_{ij}$ for the resulting derivative as a function of the two original bits (the indices here designate bits). The envelope theorem at both optima gives for the height difference
\[
 \dot\Delta_m=\frac{1}{L2^j}(\mathbb E_+ U-\mathbb E_- U).              \tag{6}
\]
Constants in $U$ disappear. By the ordered coupling, if $\|U\|_\infty\le e$ the absolute value of the expectation difference is at most $2 e D_j$. If $U$ is $a$ times the sum of the two transformed bits up to an additive constant, the difference is exactly $a D_j$. Formula (6) adds over simultaneous changes. Geometric interpolation of positive matrix entries preserves the determinant inequality because it is linear in logarithms. Thus (5) holds along all the interpolations used next.

\section{A fixed alphabet and a word giving coexistence}

Here the two tasks of separating derivatives and balancing values must be performed together. A fixed finite alphabet suffices.

\subsection*{6.1 The initial derivative}

As ideal initial matrix use the second \textbf{choice of value and first derivative} in Lemma 2, with $Y_1\ne Y_2$. As reference letter at all subsequent stages use $A(x_c,x_c)$ with its symmetric log derivative from the first part of that lemma, with $x_c$ strictly inside $[l,h_0]$. All unmarked attachments are symmetric as functions of $z$. At the ideal symmetric values $\Delta_m=0$ by reflection of the two trees. For the size derivative all symmetric terms cancel by reflection. The only remaining term is the initial pair log derivative $-iY_1-jY_2$. The two laws interchange the two root marginals, whose signed differences have opposite signs and equal absolute values. Thus
\[
 |\partial_\tau\Delta_m|=|Y_1-Y_2|D_0/(2L)\ \ge\ c_*>0              \tag{7}
\]
with a common sign for all $m$, because the initial pair's colors are fixed by $H$.

The sign and a lower bound $c_*/2$ persist for any sufficiently small uniform perturbation of these matrix values and log derivatives at all marked levels, for all $m$. Here is a direct uniformity argument. If not, take a sequence of perturbations tending uniformly to zero with violating lengths. Bounded lengths contradict finite-dimensional continuity. For lengths tending to infinity, truncate after a fixed number $J$ of stages and close there. The log-pressure jets near (2), including first leaf derivatives, change by $O(2^{-J}/L)$ uniformly by the stage estimates in \S{}4.2. The optimizer and height-derivative bounds give the same estimate for the two height derivatives. First take the sequence limit at fixed $J$, then let $J$ tend to infinity, contradicting (7). This uses bounded first log derivatives at zero only. No uniform bound on higher activity derivatives of increasingly large approximating graphs is needed.

\subsection*{6.2 Choosing actual letters}

Pick $\epsilon>0$ small. At any marked stage use the finite grid
\[
 \theta_a=-\epsilon+2\epsilon a/R,\quad a=0,\dots,R.
\]
With $s_j=1$ if the first of the two new roots is black and $s_j=-1$ otherwise, the ideal matrix at this level is
\[
 A(x_c-s_j\theta_a,x_c+s_j\theta_a).
\]
Its log entries equal the reference log entries plus $\theta_a(\sigma_1+\sigma_2-1)$, where $\sigma_i$ are the transformed bits. Choose $\epsilon$ so the arguments stay in the interval and all jets are within the stability neighborhood of (7), using continuity of $Y$. By Lemma 2 choose actual finite graphs approximating each prescribed jet for both parities. Each entry's log error in value can be made at most $\delta$, and the log derivative error as small as required in (7). Let $h=2\epsilon/R$.

Choose first $R$ sufficiently large and then $\delta>0$ sufficiently small that
\[
 h-4\delta>0,\qquad
 2(h+2\delta)<\frac{\gamma}{2}(2\epsilon-4\delta).
                                                                    \tag{8}
\]
The constants in (5) are those for the common compact value ranges before this choice. For any fixed other letters, increasing a grid index by one strictly increases the height difference, by (6) with main term $hD_j$ and error at most $4\delta D_j$. This also proves monotonicity between any two ordered grid indices.

For the all-high and all-low words the signs of $\Delta_m$ are strictly positive and strictly negative respectively, uniformly for $m\ge1$, after the initial graph is chosen sufficiently close to its ideal jet. In detail, first keep the initial ideal value, and interpolate every subsequent letter simultaneously from the symmetric reference to the selected extreme. The signed gain in absolute direction is at least
\[
 (\epsilon-2\delta)D_1/(2L)\ \ge\
 (\epsilon-2\delta)\gamma c_H'/(2L)
\]
integrated over the unit interpolation parameter, since all other contributions have the same sign. Use (6) to bound the perturbation from installing the actual initial graph by $4\delta_0/L$ if its log value error is at most $\delta_0$. Choose it small enough to preserve both signs, and its log derivatives close enough for (7). Fix these graphs once and for all.

\textbf{Choice of constants.} Fix $d,\lambda$ first. Use compact value and derivative ranges for the ideal matrices and a small margin around them, choose the default chain length $b_0$ for uniform contraction, and then choose the initial height $H$ for the two stable balls. This fixes the transmission constants in (5) and the derivative margin in (7). Choose the field amplitude $\epsilon$, then the mesh count $R$, the letter tolerances $\delta$ and finally the initial tolerance $\delta_0$. Only after selecting the finitely many realizing graphs do we need a common nonzero activity neighborhood. All these choices precede $m\to\infty$. The later choices of the number and scale of copies may depend on $s,K$. None of these bounds is asserted uniformly as $\lambda\downarrow\lambda_c(d)$.

\subsection*{6.3 Overlap and an infinite word}

For length $m$ and any prefix, consider the interval from the value with all remaining indices low to the value with all remaining indices high. If the next index is at $j<m$, the intervals for its consecutive choices overlap. To see this, start with the smaller choice and all subsequent indices high. Increase the index at $j$ by one and simultaneously decrease every subsequent index to low, along straight lines in log entries. By (6) the possible increase from level $j$ is at most
\[
 \frac{2(h+2\delta)D_j}{L2^j}.
\]
The decrease from just the next level is at least
\[
 \frac{(2\epsilon-4\delta)D_{j+1}}{L2^{j+1}},
\]
and all further contributions are nonpositive. The second expression dominates the first pointwise by (5) and (8), \textbf{in the varying model itself}. Hence the upper endpoint for the smaller choice is at least the lower endpoint for the next choice. Monotonicity gives the other inequality for overlap.

The empty-prefix interval contains zero. Repeatedly choose a child interval containing zero until just the final index remains. Its entire range has length $O(1/N)$ by (6). Thus at each length a word exists with $|\Delta_m|\le C/N$. By a diagonal subsequence these words stabilize at every fixed index, since the collection is finite. The resulting infinite word has limiting height difference zero. Indeed agreements in the first $J$ stages give differences of order $O(1/(L2^J))$ by the pressure tail estimates. Consequently \textbf{every} prefix of this one infinite word satisfies, after restoring the scalar normalizations,
\[
 M_m^\pm=M_\infty+O(1/N),\qquad
 \partial_\tau M_m^\pm=\rho_\pm+O(1/N),\qquad
 \eta=|\rho_+-\rho_-|>0.                                             \tag{9}
\]
The derivative separation follows from (7) and its stability. This step accounts for irrational as well as rational activities. It asserts existence of an infinite word and of its finite prefixes. It makes no complexity claim for computing that word from a real input.

\section{Realization in individual graphs}

Use the prefixes of \S{}6, with all normalizations restored. Choose the $k$ matchings independently and uniformly on the two $N$-sets of leaves. Write $p,r$ for the fractions of occupied leaves in the two classes. A phase is determined by the nearer of the two finite maximizing points $x_m^\pm$ of $\Phi_m$, with arbitrary tie breaking. They lie in the two small balls chosen in \S{}4.2. For a configuration let $i$ be its phase, $X$ its total size, and $d_m$ the distance of $(p,r)$ from $x_m^i$.

\textbf{Lemma 4.} For every sufficiently large $m$ some simple realization is an expander with uniform edge expansion and has
\[
 \sum_I \lambda^{|I|}\big\{\exp(cN d_m^2)+
          \exp(c(X-N\rho_i)^2/N)\big\}\le C e^{NM_\infty}.            \tag{10}
\]
Each of its phases has weight at least $c'e^{NM_\infty}$.

\emph{Proof of the averaged upper bound.} At a feasible pair $p,r$ with $Np,Nr$ integers, the expected weight is the factor weight at the two counts times
\[
 \left(\frac{(N-Np)!(N-Nr)!}{N!(N-Np-Nr)!}\right)^k.                 \tag{11}
\]
This is the probability that all matchings avoid simultaneous occupations, independent of the particular factor configuration at those counts. The coefficient bound by exponential tilting and Stirling's bounds give $\mathrm{poly}(N)e^{N\Phi_m(p,r)}$ everywhere. Outside the two small balls the fixed gap in \S{}4 absorbs this polynomial and both exponential tests in (10) for small $c$, since $|V|=O(N)$.

In the balls (11) is at most $C e^{NkJ}$. Use the unique optimizing factor tilt $t=t(p,r)$ at zero activity shift.

\textbf{Two-count lemma.} For the factor alone with its fixed finite alphabet, uniformly in the prefix, any such tilt and any sufficiently small common activity shift $\tau$, the joint probability of any two prescribed leaf counts is at most $C/N$. Here the shift acts on every vertex of the actual finite graphs.

\emph{Proof.} Expose the parents of the leaves. On each side there are $N/k$ parents. The conditional probability of absence of any parent given any prior subset of parent bits is bounded below by a fixed $a>0$ from the full one-site rule. Thus the number absent stochastically dominates a binomial with parameters $N/k,a$ by successive uniform couplings. Except with probability $O(e^{-cN})$, both sides have at least $cN$ free leaves. Given all nonleaves these leaf bits are independent, with each side having a common parameter in a compact subinterval of $(0,1)$. The binomial maximum on either side is $O(N^{-1/2})$, which proves the assertion. $\square$

\textbf{Continuation of the averaged estimate.} Let $\bar X=N\partial_\tau A_m(t,0)$ be the tilted mean size \textbf{before} fixing the leaf counts. On the two count event $E$, for small positive or negative $\tau$,
\[
 \mathbb E_{t,0}\big[\mathbf 1_E e^{\tau(X-\bar X)}\big]
 \le (C/N)\exp(CN\tau^2)
\]
by the same point bound under the shifted tilt and the Hessian bound in \S{}4.2. Choosing $\tau$ proportional to $\pm u/N$ with a sufficiently small constant, since $u\le |V|=O(N)$ suffices, gives
\[
 \Pr_{t,0}(E,\ |X-\bar X|\ge u)\le (C/N)e^{-c u^2/N}.
\]
Integrating gives the joint exponential square moment with a smaller exponent and the same $C/N$ prefactor. By smoothness, (9) and the envelope formula,
$|\bar X-N\rho_i|\le C(Nd_m+1)$ in the appropriate ball. The uniform quadratic drop there absorbs the shift using $(a+b)^2\le2a^2+2b^2$. Hence the expectation contribution to (10) per density pair in the balls is bounded by
\[
 \frac{C}{N}e^{NM_\infty-cN d_m^2}.
\]
The two-dimensional Gaussian sum on a grid of mesh $1/N$ is $O(N)$, proving the averaged bound.

\emph{Expansion and simplicity.} We give details since there may be just two matchings. In the completed graph retain, as an abstract skeleton, the two rooted trees with all unary paths suppressed, and the matching edges. Each internal tree vertex has between two and $k$ children. There are at most $4N$ skeleton vertices. The following argument gives expansion with probability $1-o(1)$ using just the \textbf{first} matching.

For a set of $t$ skeleton vertices, $1\le t\le |V_{\rm skel}|/2$, suppose its cut has at most $\epsilon t$ edges. Write $a,b$ for its leaf counts. Counting child edges out of the internal vertices of the set gives
$2(t-a-b)\le t+\epsilon t$, and applying the same argument to the complement gives $2N-a-b\ge(1-\epsilon)t/2$. Also $|a-b|\le\epsilon t$ by the matching. For $\epsilon\le1/10$ we have
\[
 \min(a,N-a,b,N-b)\ge t/6.
\]
The number of candidate sets with this few tree cuts is at most
$4\sum_{j\le\epsilon t}\binom{4N}{j}\le4(4eN/(\epsilon t))^{\epsilon t}$,
since the two root bits and the cut tree edges determine the set. For each set the uniform image of its first leaf subset must be within Hamming distance $\epsilon t$ of the other. The probability is at most
\[
 (eN/(\epsilon t))^{\epsilon t}/\binom Na.
\]
With $u=\min(a,N-a)$, $\binom Na\ge(N/u)^u$, $u\ge t/6$ and $u\le\min(t,N/2)$. Hence $\log\binom Na\ge c t\log(4N/t)$ for an absolute $c>0$. Taking fixed $\epsilon$ sufficiently small bounds the union probability at size $t$ by $4\exp(-c' t\log(4N/t))$. This tends to zero at fixed $t$ and is summable uniformly because $t\le2N$. The claim follows.

To pass to the full graph retain the bounded-length subdivisions and add the auxiliary pieces and closing edge. The original skeleton vertices each have a connected cluster of at most a fixed number $B_*$ of vertices, partitioning the full graph, with every skeleton edge represented by an edge between the corresponding clusters. Indeed assign each suppressed unary path to one endpoint, and allocate every attached component along a spanning forest rooted at the incident pair, splitting between the two roots if necessary. Path lengths and attachment sizes are bounded for the fixed finite alphabet. A cut with $h$ partial clusters costs at least $h$ edges. For a subset of size $t$ at most half the full order there are at least $t/B_*-h$ full clusters on each side. Applying skeleton expansion to the full clusters on the first side and discounting at most $d h$ edges to partial clusters gives a second lower bound $\epsilon(t/B_*-h)-d h$. Together these prove uniform expansion.

The probability of pairwise edge-disjoint matchings is bounded below for fixed $k$. After $j$ disjoint matchings the allowable matrix is $(N-j)$-regular, so the van der Waerden permanent theorem gives conditional probability at least $(1-j/N)^N$. No leaf-to-leaf edges existed in the factor. Combining simplicity, expansion and Markov's inequality for the sum in (10) selects one realization with (10).

\emph{Both phases in this realization.} For either optimizer use the optimizing tilted law on the entire factor as a \textbf{single} local belief. On each matching edge use probabilities $p,r,1-p-r,0$ on $10,01,00,11$ at this optimizer. The beliefs agree on every site by transitivity of the leaf marginals of the factor. The other vertices occur only in the large factor. Complement the white bits. Every factor is log-supermodular, including the product comprising the single large factor. By \href{https://arxiv.org/pdf/1202.6035}{Ruozzi's Bethe lower bound}, the partition sum with extra weight $e^{t(p-r)}$ for any real $t$ satisfies
\[
 Z(t)\ge \exp\{NM_m^i+t(p_m^i-r_m^i)\},\qquad
 (p_m^i,r_m^i)=x_m^i.                                               \tag{12}
\]
Indeed the factor contributes its entropy plus log weights, $NB_m$ at the optimizer, and each matching edge contributes $J$, incorporating the site entropy corrections. Put the additional unary terms into the large factor. In particular, the log activity shifts per leaf on the two sides are $t/N$ and $-t/N$. Thus the total factor is $e^{t(p-r)}$. The scalar $t$ in (12) is distinct from the two-dimensional optimizing tilt. Local consistency here means agreement on individual variable marginals as in \href{https://arxiv.org/pdf/1202.6035\#page=8}{Ruozzi, \S{}2.2 and Corollary 4.2}, even when two factors both contain the same two leaves. The local beliefs need not share a prescribed two-site joint marginal. The local marginal polytope in \href{https://arxiv.org/pdf/1202.6035\#page=3}{Ruozzi, \S{}2.2} requires agreement between each factor and its single-site marginals only. In particular the two-site marginal inside the large factor need not coincide with the matching-edge belief on those same sites. Hard zeros can be approached through positive edge weights at the forbidden pairs, with zero belief there throughout.

There is $\delta>0$ with $p_m^+-r_m^+\ge\delta$ and $p_m^--r_m^-\le-\delta$. From (10) the portion of $Z(t)$ with $p-r<\delta/2$ for $t>0$ is at most $Ce^{NM_\infty+t\delta/2}$. Take a sufficiently large fixed $t$ and use (9), (12) to see that the remaining portion has at least a constant times $e^{NM_\infty}$ even after removing the tilt, which costs at most $e^t$. The portion of this remainder outside the plus ball is exponentially small by (10), since the minus ball is separated. Reversing the tilt proves the minus case. This proves Lemma 4. $\square$

Consequently conditionally on either phase
\[
 \Pr(|X-N\rho_i|\ge u\mid i)\le C e^{-c u^2/N}.                      \tag{13}
\]
The two-window and variance conclusions follow from (9), (13) and the positive phase weights. The mean differs by $O(\sqrt N)$ from the average of the centers with the phase probabilities as weights. A small linear neighborhood of the mean therefore has exponentially small mass. A mode has probability at least $1/(n+1)$, proving the assertion for every mode.

Writing the phase probabilities as $\pi_\pm$, uniformly on compact complex $w$-sets,
\[
 \frac{P_G(\lambda e^{w/N})}{P_G(\lambda)}
  =\pi_+e^{w\rho_+}+\pi_-e^{w\rho_-}+O(N^{-1/2}).
\]
This follows by (13) and the uniform Lipschitz bound for the exponential on the bounded range of $X/N$. Divide by $\pi_-e^{w\rho_-}$. The principal part has a simple root at $w_*=(\log(\pi_-/\pi_+)+i\pi)/(\rho_+-\rho_-)$. On $|(w-w_*)(\rho_+-\rho_-)|=1/2$ it has modulus bounded below uniformly, and these circles lie in a common compact set. Rouché gives a zero at distance $O(1/n)$ from $\lambda$. For the reverse inequality use $|(z/\lambda)^j-1|\le e^{1/3}-1<1$ when $|z/\lambda-1|\le1/(3n)$ and $0\le j\le n$.

\section{Many peaks without choosing the sign of a phase bias}

Write $\rho_0<\rho_1$ for the two limiting centers per $N$. The graphs of \S{}7 are available at the sizes $N=L2^m$ for all sufficiently large $m$. We first describe the connections and a bound on the effect on a single graph.

In each of $q$ graphs replace the top closing edge as follows. Label its endpoints black and white by actual color. Join the black endpoint of each graph to the white endpoint of the next cyclically through a chain of $b$ ordinary pieces. All degrees are restored to $d$. Each original graph remains connected with its closing edge removed, since the two tree sides are joined by matchings. The new graph is connected, bipartite and simple. Choose $b=O(1+\log q)$, at least one, so the transfer matrix of each chain, up to a scalar, has entries $u_i u_j(1+\theta_{ij})$ with $u_i>0$ fixed and $|\theta_{ij}|\le1/(4q)$, by \S{}3. After summing the chains the law on the remaining vertices is between two constant multiples of a product law, uniformly in $q$. In that law the closing edge is removed and its two endpoints receive factors $u_i,u_j$.

Removing the edge can make previously forbidden configurations possible. To compare, send every newly allowed configuration with both endpoints occupied to the configuration with the black endpoint deleted. The map preserves leaf counts and phase, changes size by one and has multiplicity at most two including the unchanged configurations. The weight ratio is bounded in terms of $\lambda$ and the positive $u_i$. Conversely all old configurations are retained with bounded-below weight ratios. Hence (13) and phase probabilities bounded below persist under the product law. In particular there is a fixed $D$ with absolute log odds of each high-size phase at most $D$.

\textbf{A carrying bound.} Take a fixed integer $R_*>2e^D$ identical independent copies at each binary place $j=0,\dots,m'-1$, where $m'=\lceil\log_2 s\rceil$. Copies at different places may have unrelated probabilities. Let $b_j$ count the high phases in the copies at $j$, and let $W_a$ be the probability of $\sum_j 2^j b_j=a$. Every integer from $0$ to $A_*=R_*(2^{m'}-1)$ occurs, by induction on the number of places. There is a constant $C_0$ with
\[
 W_\ell/W_a\le C_0^{|\ell-a|}.                                       \tag{14}
\]
Indeed for a digit pattern of value $a<A_*$, increase the first nonfull digit by one and lower every preceding full digit from $R_*$ to $R_*-1$. The new value is $a+1$. For each preceding digit, the ratio of the old binomial probability to the new one is at most $e^D/R_*<1/2$. At the changed nonfull digit it is at most $R_*e^D$. For a fixed image pattern and fixed number of carries there is at most one preimage. Summing the geometric bound yields $W_a\le2 R_*e^D W_{a+1}$. Interchanging high and low digits gives the reverse bound. This proves (14) without requiring a reflection that exchanges the two phase masses.

Now put $S=2^{m'}$. Let $F_0$ be the least available leaf size $L2^m$ at least $A S\log K$, with $A$ a sufficiently large constant. Use the above copies with $N_j=2^j F_0$, thus $q=R_*m'$ and
\[
 Q=\sum_j R_*N_j=R_*(S-1)F_0,\qquad g=\eta F_0,\qquad
 c_a=\rho_0 Q+ag.
\]
Conditional on any phase pattern of value $a$ under the product law, the total size $X_*$ on the retained vertices satisfies
\[
 \Pr(|X_*-c_a|\ge u\mid\text{pattern})\le C e^{-c u^2/Q}.
\]
In fact (13) integrates to an $L^p$ bound $C\sqrt{pN_j}$ on each deviation for $p\ge1$. The triangle inequality and the geometric sum give $C'\sqrt{pQ}$, since $R_*$ is fixed. Use Markov with $p$ proportional to $u^2/Q$ and enlarge the constant for small $u$. There are at most $2dbq\le g/32$ added vertices by increasing $A$ uniformly.

Take windows on the integers of radius $g/8$ at the centers and at consecutive midpoints. In the real graph a center window has probability at least $c_2 W_a$ by requiring $|X_*-c_a|\le g/16$ and using the product-law comparison. A midpoint window between $a$ and $a+1$ requires a deviation of at least $(1+h)g/4$ from a pattern at index distance $h$ to the nearer endpoint. At most two indices occur at each $h$. By (14) the midpoint probability is therefore at most
\[
 C_3\min(W_a,W_{a+1})\sum_{h\ge0}
 C_0^{h+1}e^{-c_3(h+1)^2g^2/Q}.
\]
Since $g^2/Q\ge(\eta^2/R_*) A\log K$, this is at most $c_2\min(W_a,W_{a+1})/(8K)$ for one large constant $A$ independent of $s,K$. Every window contains between $g/8$ and $g/2$ integers and the midpoint windows lie in the support by downward closure. Taking maximum terms in center windows and minima in midpoint windows gives the required depth, with at least $s$ peaks. The full order is $O(Q)=O(s^2\log K)$.

\section{The general lower bound}

Here is a weighted version with explicit dependence. Set $D=d+1$, $E=\max(1,\lambda D)$ and $C_\lambda=\max(1,\lambda)$. For a graph of maximum degree at most $d$, write $b_j$ for the expected number of addable vertices in a uniform independent $j$-set. Double counting gives
\[
 w_{j+1}/w_j=\lambda b_j/(j+1),\qquad b_{j+1}\ge b_j-D
\]
whenever the next level exists. Indeed size-biasing by the addable count and then inserting uniformly gives the next uniform level. Size bias can only increase the initial expectation, and insertion destroys at most $D$ options.

In each of the first $s-1$ peak intervals choose a maximum at $p$ preceding its designated valley $p+t$. We may maximize also on the left endpoint 0 of the first interval. Then $w_p\ge K w_{p+t}$, the descent intervals are disjoint except possibly endpoints, and for $p>0$ we have $\lambda b_{p-1}\ge p$. For $t\le p/(2E)$,
\[
 \log K\le\sum_{j=1}^t\log\frac{p+j}{p-\lambda Dj}
 \le 3Et^2/p.
\]
Integrate $f(x)=\sqrt{\log(e C_\lambda n/x)/x}$ over $[p,p+t]$. For such a short descent the integral is at least $t/\sqrt{1.5p}\ge\sqrt{\log K}/(3E)$. For longer descents one needs an upper bound on $\log K$ relative to $p$. When $\lambda<1$, $w_{p+t}$ need not be at least one. Instead use $a_{p+t}\ge1$ to get
\[
 \log K\le p\log(e n/p)+t|\log\lambda|
\]
for $p>0$, and use the same formula with first term zero for $p=0$. If the first term is at least $\frac12\log K$, integrate just up to $p(1+1/(2E))$. This gives at least
\[
 \frac{\sqrt{\log K}}{2E\sqrt 2}
 \sqrt{\frac{1-\log 1.5}{1.5}}\ \ge\ \frac{\sqrt{\log K}}{5E}.
\]
Otherwise $t|\log\lambda|\ge\frac12\log K$ (so $\lambda\ne1$), and $p<2Et$ gives an integral at least
$\sqrt{t/(2E+1)}\ge\sqrt{\log K/(2(2E+1)|\log\lambda|)}$.
These arguments include the possible endpoint peak at zero.

The total integral is at most $2\sqrt{n(3+\log C_\lambda)}$ by substituting $x=nu^2$ and Jensen's inequality. Thus $n=\Omega_{d,\lambda}(s^2\log K)$. At $\lambda=1$ the estimate directly gives $n\ge (s-1)^2\log K/(300 D^2)$. The constants here are for convenience.

\section{Verification boundary}

The proof is an existence argument. In particular no claim is made that the limiting word, the sizes of auxiliary graphs or a chosen matching realization are efficient to compute. The accompanying script \texttt{verify.py} checks finite identities, covering and carrying operations and small graph computations. The infinite-word argument, the analytic bounds, the Bethe lower bound and the asymptotic selection are mathematical steps, not inferred from numerical evidence.

\division{Part II}{Eventual unimodality below the threshold}{II \enspace / \enspace SUBCRITICAL ACTIVITIES}
\section{Statements and background}

For a finite simple graph $G$ on $n$ vertices let $a_k$ be the number of independent sets of cardinality $k$. Write $P(z)=\sum a_k z^k$. Use the positive support $0\le k\le\alpha(G)$. A weak local maximum is a coefficient at least as large as its neighbors, with values beyond the support set to zero. Following [EP], $s$ peaks of depth $K$ means that there are indices
\[
u_1<v_1<u_2<\dots<v_{s-1}<u_s,\qquad K a_{v_i}\le \min(a_{u_i},a_{u_{i+1}}).
\]
This condition allows plateaus. Maximizing on intervals between successive valleys gives actual local maxima.

\textbf{Theorem A.} For every sufficiently large graph of maximum degree at most five, the sequence $(a_k)$ is unimodal. In fact there is an absolute $\epsilon>0$ such that $a_k^2>a_{k-1}a_{k+1}$ for $1\le k\le \mu+\epsilon n$ within the support, where $\mu=P'(1)/P(1)$, and all local maxima are within $o(n)$ of $\mu$. The sequence strictly decreases beyond this prefix. The same unimodality conclusion holds for $(a_k\lambda^k)$ at any fixed $0<\lambda<\lambda_c(\Delta)$ for graphs of degree at most $\Delta\ge3$, with
\[
\lambda_c(\Delta)=(\Delta-1)^{\Delta-1}/(\Delta-2)^{\Delta}.
\]

In particular $\lambda_c(5)=256/243>1$, whereas $\lambda_c(6)=3125/4096<1$. Combining Theorem A with Part I at $d=6$ shows that six is the smallest maximum degree admitting arbitrarily large non-unimodal examples. We do not determine whether small exceptions exist at degree five. We make no assertion at the critical activity.

Bhattacharyya and Kahn [BK] gave non-unimodal bipartite examples and Galvin [G] established partial unimodality for regular bipartite graphs. The local limit and curvature techniques for forests [F] and bounded-degree local limit estimates [JPSS] motivate the following approach. We first show that every candidate peak obeys approximate local Gibbs identities, including peaks far into a tail. We then use tilted coefficient estimates in a neighborhood of the mean to control the entire sequence.

\section{Every local maximum looks locally Gibbs in the uniqueness region}

Fix $\Delta$ and $\lambda>0$, and consider a weak local maximum $k$ of $a_k\lambda^k$. Constants may depend on these fixed parameters. Let $U_j$ be the uniform law on independent $j$-sets. Write $F(I)$ for the number of addable vertices, $b_j=\mathbb E_{U_j} F$, and $D=\Delta+1$. Double counting and the two inequalities at the peak give
\[
b_j=(j+1)a_{j+1}/a_j,\qquad b_{k-1}\ge k/\lambda,\qquad b_k\le (k+1)/\lambda.
\]
In particular $k=\Omega(n)$ from $b_k\ge n-Dk$, and $k>0$ for large $n$. Bias the law $U_{k-1}$ by $F/b_{k-1}$ and add one uniformly random available vertex. The resulting set has law $U_k$, and the reverse step deletes a uniformly chosen member. Insertion destroys at most $D$ options, so
\[
b_k\ge b_{k-1}+\frac{\operatorname{Var}_{U_{k-1}}F}{b_{k-1}}-D.
\]
It follows that $b_{k-1}=k/\lambda+O(1)$ and the variance in this inequality is $O(n)$. Thus the biased law is within $O(n^{-1/2})$ in total variation of $U_{k-1}$. A reverse deletion hits a specified set of $m$ vertices with probability at most $m/k$. On every fixed-size window, the two consecutive uniform laws therefore differ by $O_m(n^{-1/2})$ in total variation.

For a vertex $v$ and a local event $E$ on at most $m$ other vertices, deleting $v$ yields
\[
U_k(v\in I,E)=\frac{k}{b_{k-1}} U_{k-1}(I\cap N[v]=\varnothing,E)
=\lambda U_k(I\cap N[v]=\varnothing,E)+O_{m,\Delta,\lambda}(n^{-1/2}).
\]
This estimate holds for every choice of vertices, including choices depending on the graph. It is essential here that $E$ does not inspect $v$.

Fix a radius $R$ and expose the sphere of radius $R$ about any $v$. Inside it, for each legal assignment and fixed sphere pattern, use the displayed identity to delete its occupied vertices one at a time. The event specifying all other spins in the ball is a fixed-size local event, and every neighbor of an interior vertex lies in the ball. Thus the joint probability of that inside configuration and the sphere pattern equals the probability with empty interior and that pattern times $\lambda^{\#\text{occupied inside}}$, up to $O_R(n^{-1/2})$. Summing over the finitely many configurations shows that the central marginal is within $O_R(n^{-1/2})$ of a mixture of ordinary hard-core marginals with legal sphere conditions. This computation involves no division by the probability of a rare sphere pattern.

For $\lambda<\lambda_c(\Delta)$ the correlation decay theorem of Weitz [W] bounds the oscillation of the central marginal over all feasible such conditions by a quantity tending to zero with $R$, uniformly in the graph. The unrestricted hard-core marginal is itself such a mixture. Summing over centers, first letting $n\to\infty$ and then $R\to\infty$, gives
\[
|k-\mu(\lambda)|=o(n),\qquad \mu(r)=rP'(r)/P(r).
\]
This is uniform over the graphs and over all their weak local maxima. A far-tail bump of negligible mass would still have to pass the same argument.

\section{Curvature through a linear prefix}

We include details to distinguish the precision needed for curvature from that of an ordinary local limit theorem. Fix $0<L<\lambda_c(\Delta)$. Under the hard-core law with activity $r\in(0,L]$, let $X$ be the independent-set size, $\sigma^2(r)=\operatorname{Var}_r X$. Uniformly,
\[
c nr\le \sigma^2(r)\le C nr,\qquad
|\mathbb E_r e^{itX}|\le \exp(-c nr\sin^2(t/2))\quad (|t|\le\pi).
\]
Indeed, greedily choose $\Omega_\Delta(n)$ centers at pairwise distance at least four. Conditional on the exterior of their closed neighborhoods, these neighborhoods are independent since no edges join them. Each admits the empty choice and the center alone with probabilities at least $(1+L)^{-D}$ and $r(1+L)^{-D}$ respectively. Taking two independent copies of each block size gives the variance lower bound and the modulus bound by the cosine difference formula, followed by averaging.

For the upper variance bound and Taylor estimates, Peters and Regts [PR, Theorem 1.1] give a common open zero-free neighborhood of $[0,L]$. Thus for small fixed $|t|$ the distance from $re^{it}$ to every root is uniformly bounded below. Factoring $P$ into at most $n$ linear factors and differentiating their logarithms shows that the second and third derivatives of $\log P(re^{it})$ are $O(nr)$ there. In particular
\[
\log \mathbb E_r e^{it(X-\mu(r))}
=-\tfrac12\sigma^2(r)t^2+O(nr |t|^3).
\]

If $\mu(r)=k$ is an integer and $nr\to\infty$, Fourier inversion with $\phi(t)=\mathbb E_r e^{it(X-k)}$ gives
\[
2\Pr_r(X=k)-\Pr_r(X=k-1)-\Pr_r(X=k+1)
=\frac1{2\pi}\int_{-\pi}^{\pi}(2-2\cos t)\phi(t)\,dt
\sim \frac1{\sqrt{2\pi}\sigma^3(r)}.
\]
For the equivalence, put $u=\sigma t$ and multiply by $\sigma^3$. The integrand is dominated by $C u^2e^{-c'u^2}$ and converges pointwise to $u^2e^{-u^2/2}$. Strict positivity and the arithmetic-geometric mean inequality imply strict log-concavity at $k$, unchanged by exponential tilting.

Every integer $1\le k\le\mu(L)$ is attained by a unique such $r$, since $d\mu/d\log r=\sigma^2$. Along any sequence $k\to\infty$ we have $nr\ge k$ by the one-site conditional probabilities. For bounded $k$ the count is $\binom nk(1+O_{k,\Delta}(1/n))$ by excluding sets containing an edge, so strict log-concavity holds there as well. This subsequence argument proves the uniform prefix assertion. Finally choose $L>\lambda$ still below the threshold. Integrating the lower variance bound gives $\mu(L)-\mu(\lambda)\ge c n(L-\lambda)$. Every weak local maximum lies strictly inside this prefix for large $n$ by \S{}2. Strict log-concavity there and the absence of any subsequent local maximum give the asserted shape, including a possible two-term plateau. Indeed, if $w_j=a_j\lambda^j$ and $w_{j+1}\ge w_j$ beyond the prefix, the largest term on the suffix starting at $j+1$ would be a forbidden weak local maximum. Strictly decreasing consecutive ratios in the prefix allow two adjacent terms to tie for the mode. For $\Delta=5$ the threshold is $256/243>1$. This proves A.

\division{Part III}{An explicit 38-regular graph on 271,804 vertices}{III \enspace / \enspace AN EXPLICIT EXAMPLE}
\textbf{Theorem.} There is a fully specified simple connected 38-regular bipartite graph on 271,804 vertices for which
\[
 2000\,\min(a_{67301},a_{67517})>2001\,a_{67402}
\]
in the ordinary independent-set sequence. The proof below and its integer verifier \texttt{finite\_witness.py} are independent of the large-order existence theorem. The script \texttt{stream\_graph.py} generates the graph from the rules below and tests its degree and connectivity.

\section{Graph}

Take $d=38$, $m=1834$, $n=920$ and $P=5m+24n=31,250$. Use cyclically indexed vertices $L_i,R_i$ for $0\le i<P$ and put edges $L_i R_{i+j}$ for $1\le j<d$, with indices modulo $P$. There is \textbf{no} same-index core edge. Partition the positions into consecutive groups in a cyclic word of $m$ letters A of length 5 and $n$ letters B of length 24.

For definiteness define the word by a recursion $S(A,B,m,n)$ for arbitrary input words. If $n>m$ interchange the two words and their counts. If $n=0$ return $A^m$. Otherwise write $m=kn+r$, $0\le r<n$, put $C=A^kB$, and return $S(C,AC,n-r,r)$. Concatenation is meant here. The total number of input words decreases and the specified counts are preserved. The recursion is also a short recipe for multiplying transfer matrices.

Give each group its own $K_{d,d}$ with parts $X,Y$ and delete the $t$ edges $x_0 y_j$, $0\le j<t$, for its length $t$. In type A add $L_i y_j$ and $x_0 R_i$ where $i$ is position $j$ in the group, with local numbering starting at 0. In type B reverse left and right in the entire satellite rule, including the deleted star, keeping the core edges unchanged. Each degree becomes $d$. Every satellite is connected since $t<d$ and all but one of its vertices on the center side still see the entire opposite side. The core is connected since shifts 1 and 2 alone connect all positions. The full graph has $2P+2d(m+n)=271,804$ vertices.

\section{Pure contributions}

Let $T=1+z$. For type A the polynomial of satellite extensions when there are $q$ selected left core vertices and right nonemptiness indicator $b$ within the group is
\[
 F_t(b,q)=T^{d-b}+T^{d-q}-1+(1-b)z(T^{t-q}-1).
\]
The first two choices are subsets of either pure side, with the empty set counted twice. The only mixed choices must take $x_0$ and a nonempty subset of surviving nonneighbors. Interchange the two sides for B. Thus the contributions for right core empty and left core empty for A are respectively
\[
 U_t=\sum_{q=0}^t\binom tq z^q F_t(0,q),\qquad
 V_t=F_t(0,0)+(T^t-1)F_t(1,0).
\]
For B interchange $U_t,V_t$. Write $L=U_5^m V_{24}^n$ and $R=V_5^m U_{24}^n$. These two full products include the same contribution
$E=F_5(0,0)^mF_{24}(0,0)^n$ from the empty core. Therefore
\[
 P_G=L+R-E+H
\]
with $H$ the polynomial for both core sides nonempty. We compute tight \textbf{coefficient} bounds for $L+R$, an upper bound for the \textbf{total} $H(1)$, and an independent upper bound for any single coefficient of $H$ relative to that total. Below all masses are in units of $L(1)$.

\section{Exact transfer at one}

The state $w\in\{0,\ldots,d-1\}$ before a position is the number of consecutive positions from there in which a right selection is blocked by earlier left selections. A left selection resets the state for the next position to $d-1$. If no left selection is made the state decreases by one, stopping at zero. The two core vertices at a position may both be selected when the incoming state is zero. On a cycle of length $P>d$, every fixed legal core assignment yields a unique closed state trajectory, since the previous $d-1$ positions determine the current state. Thus the trace of the ordered product gives $P_G(1)$, with no rotation quotient.

Let $F(q,j)$ be the integer satellite count for $q$ left and $j$ right selections, namely $F_t(\mathbf1_{j>0},q)$ at one in A and $F_t(\mathbf1_{q>0},j)$ at one in B. Write $g(q,a)=\sum_{j=0}^a\binom aj F(q,j)$. For the row indexed by $w$ of the group transfer, accumulate the following.

\par\noindent\textbullet\enspace If no left core vertex is chosen, add $g(0,\max(t-w,0))$ at output $\max(w-t,0)$.
\par\noindent\textbullet\enspace With first left selection at $i$ and none later, add $g(1,\max(i+1-w,0))$ at output $d-t+i$.
\par\noindent\textbullet\enspace With first and last left selections $i<j$, add
\[
 \sum_{q=0}^{j-i-1}\binom{j-i-1}{q}g(2+q,\max(i+1-w,0))
\]
at output $d-t+j$.

Indeed $t<d$ makes any right selection after the first left impossible, whereas a right selection at that first position is allowed if the incoming restriction has expired. Choices strictly between the prescribed first and last left positions are unrestricted on the left.

The verifier divides each group matrix by its pure left mass at one and uses dyadic upper rounding at each entry and each product. Nonnegativity makes this an upper enclosure for $P_G(1)/L(1)$. The small check also compares both orientations to direct black-subset enumeration on a 20-vertex graph with $d=3$ and two groups of length two.

\section{An atom bound for the mixed contribution}

Condition on \textbf{any} core assignment. The satellites are independent. For a given type A satellite classify first by its occupied side.

\par\noindent\textbullet\enspace If no $Y$ vertex is taken, the $d-b$ available vertices in $X$ are fair independent bits.
\par\noindent\textbullet\enspace If only $Y$ vertices are taken and at least one is taken, reveal the position $j\ge1$ of the first taken vertex in a fixed ordering of the $d-q$ available vertices. There remain $d-q-j$ free fair bits.
\par\noindent\textbullet\enspace If both sides are used, reveal the first taken vertex at position $j$ among the $t-q$ surviving special vertices. There remain $t-q-j$ free fair bits.

The B calculation interchanges the names. Let $D_i$ be the positive part of $d-t$ minus the number of such free bits in satellite $i$. For $h\ge1$,
\[
 \Pr(D_i=h)\le 2\cdot2^{-h}.
\]
The first class contributes nothing since $t\ge1$. In the second, $h=q+j-t\le j$ and that category has probability at most $2^{-j}$ by division by the satellite total, at least $2^{d-q}$. In the third, $h=d-2t+q+j\le d-t+j$ and its probability is at most $2^{-(d-t+j)}$. Each class has at most one $j$ for a positive $h$.

It follows that $\mathbb E(6/5)^{D_i}\le1+2\sum_{h\ge1}((6/5)^h-1)2^{-h}=2$. With probability at least $1-(2/(6/5)^4)^{m+n}$ the sum of the deficits is at most $4(m+n)$. Given the revealed categories, the remaining size is a fixed shift of a fair binomial with at least
\[
 B=m(d-5-4)+n(d-24-4)=62,386
\]
trials on that event. Convolution with another probability cannot increase its largest atom. The exact integer comparison
\[
 (2/(6/5)^4)^{m+n}+\binom B{B/2}2^{-B}<1/300
\]
therefore proves $[z^k]H\le H(1)/300$ for all $k$ by averaging over mixed core assignments.

\section{Reproducible inequalities}

Run the verifier with Python 3.10+ and the standard library. It uses $Q=2^{80}$. For each univariate pure group polynomial divide by its mass and round coefficients down to multiples of $1/Q$. At every convolution round down again. Products of the scaled coefficient arrays are packed with base $2^{168}$. There is no interdigit carry since the two arrays have nonnegative sums at most $Q$ each and each convolution entry is at most $Q^2$. Leading and trailing zero runs are removed, keeping the index shift. Powers are computed by squaring.

Let $r=\lfloor Q R(1)/L(1)\rfloor$. If $p_j,q_j$ are the resulting lower integers for the two normalized products in units of $1/Q$, then $\ell_j=Qp_j+r q_j$ is a lower integer in units of $1/Q^2$ for $[z^j]\,(L+R)/L(1)$. An upper bound for all its rounding loss in the same units is $\epsilon=Q(Q+r+1)-\sum_j\ell_j$. Write $t_*$ for the trace upper integer in units of $1/Q$. The code verifies $E(1)/L(1)\le1/Q$ and $0<(t_*-Q-r+1)/Q<0.0058$. Thus
\[
 \frac{\ell_j-Q}{Q^2}\le\frac{a_j}{L(1)}
 \le\frac{\ell_j+\epsilon}{Q^2}+\frac{t_*-Q-r+1}{300Q}.
\]
At the specified outer indices the lower bound is at least $24816258/10^{10}$ and at the middle index the upper bound is at most $24796696/10^{10}$. These imply the theorem. The choices of group lengths and multiplicities arose from a numerical search. No floating-point values are used in this certificate, and no minimality is claimed.

\division{Part IV}{A 21-regular graph on 73,440 vertices by averaging}{IV \enspace / \enspace AN AVERAGING ARGUMENT}
\textbf{Theorem.} Some connected simple 21-regular bipartite graph on 73,440 vertices satisfies
\[
 100\min(a_{17952},a_{18136})>103a_{18042}.
\]
This is a \textbf{finite averaging proof}. The matching realization is not specified. For an explicit edge recipe yielding a larger counterexample, see Part III. The verifier \texttt{finite\_average.py} uses integer routines in \texttt{finite\_witness.py}. Keep both files together and run the former with Python 3.10+.

\section{Four satellites per group}

Use $d=21$, $r=4$, $k=d-r=17$. On each side of the core take
\[
 P=6m+20n=4212,\qquad m=252,\quad n=135.
\]
Use $m$ groups A with 6 positions each and $n$ groups B with 20. The satellite rule is exactly that of Part III, \S{}1, now with \textbf{four disjoint satellites for each group}, each attached to the same core positions of its group. This uses four degrees at each core vertex. The core edges are $k$ perfect matchings, sampled in order, each uniformly among those avoiding all previous edges. Every remaining regular bipartite graph of positive degree has a perfect matching by Hall's theorem. All completed graphs are simple and 21-regular, and their order is
\[
 2(P+dr(m+n))=73,440.
\]

Write
\[
 F_t(b,q;z)=(1+z)^{d-b}+(1+z)^{d-q}-1+
 (1-b)z((1+z)^{t-q}-1).
\]
With $i$ selected left and $j$ selected right core vertices in a group the polynomial of its satellite choices is
\[
 W_t(i,j;z)=F_t(\mathbf1_{j>0},i;z)^4
\]
for A. For B exchange $i,j$ in this formula. In either case the pure left group polynomial is $\sum_i\binom ti z^i W_t(i,0;z)$, and the pure right version interchanges the counts. Their full products over groups are $L,R$. Their intersection is the empty-core polynomial $E$, and $H$ denotes the contribution with both sides of the core nonempty. Thus $P_G=L+R-E+H$ with only $H$ dependent on the matchings.

\section{A switching estimate in the simple model}

Fix a subset $S$ of one core side of size $s$ and a subset $T$ of the other side of size $u\le P/2$. Write
\[
 C=\prod_{a=0}^{k-1}\frac P{P-2a}.
\]
The probability of avoiding $S\times T$ in all matchings satisfies
\[
 \Pr(\text{avoid})\le
 \left(\frac{\binom{P-s}{u}}{\binom Pu}\right)^k C^u
 \ \le\ \big(C(1-s/P)^k\big)^u.                                  \tag{1}
\]
When $s+u>P$ the probability vanishes. To prove the estimate, condition on any $a$ earlier successful matchings and expose the next uniform allowed matching at the rows of $T$ one at a time. After $i$ successful exposures there are $D=P-i$ rows and columns left. Every edge from the next row to $S$ is still allowed, and every column has at most $a$ forbidden rows. In any completion sending the next row outside $S$, exchange its image with the row currently mapped to a column of $S$. At least $s-a$ such exchanges are legal. From a completion hitting $S$ there are at most $D-s$ reverse choices. Hence the conditional probability of another miss is at most $(D-s)/(D-a)$, also trivially if $s\le a$. Multiply over rows, noting $D/(D-a)\le P/(P-2a)$, and then over the matching steps. The same argument applies in either direction.

If the core disconnects, some component has equal side sizes $u\le P/2$, positive. For those two subsets the matchings avoid the chosen $u$ rows against the complement of the chosen $u$ columns. Using the first bound in (1) and a union bound,
\[
 \Pr(\text{disconnected})\le
 \sum_{u=1}^{\lfloor P/2\rfloor}\binom Pu^{2-k} C^u
 \le \sum_{u\ge1}(C2^{2-k})^u<1/1000,
\]
since $\binom Pu\ge(P/u)^u$ and the verifier checks $1001C<2^{k-2}$. Connectedness of the core implies connectedness of the full graph.

\section{Bounding the expected mixed contribution}

Choose the side with the larger selected core count as the majority. We sum both directions, allowing an overcount for ties. In a given direction use the notation $S,T$ and $s,u$ from (1) with $1\le u\le s$. Normalize by that direction's pure mass, $L(1)$ or $R(1)$. Use $W_t(i,j)$ for the integer at $z=1$ with $i$ now the majority count and $j$ the minority count, exchanging the arguments if necessary. Put $Z_t=\sum_i\binom ti W_t(i,0)$ with group type understood.

\subsection*{Minority sizes 1 to 4}

For $0\le j\le4$, $0\le b\le4k$, create the single-group array
\[
 D_{j,b}=Z_t^{-1}\sum_{i=0}^t
  \binom ti\binom tj W_t(i,j)(t-i)^b .
\]
Use $0^0=1$. Combine two arrays by
\[
 (D*D')_{j,b}=\sum_{h=0}^j\sum_{\ell=0}^b
   \binom b\ell D_{h,\ell}D'_{j-h,b-\ell}.
\]
The binomial theorem shows that the full product $D^*$ records the moments of $P-s$ with the specified minority count, prior to imposing matching edges. Dropping $u\le s$ for this nonnegative upper bound and applying (1) gives an expected normalized contribution at most
\[
 \sum_{u=1}^4 \frac{C^u D^*_{u,ku}}{P^{ku}}.                          \tag{2}
\]
The multiplication uses only entries within the two cutoffs. All entries and products are rounded \textbf{up} at scale $Q=2^{80}$.

\subsection*{Minority sizes at least 5}

Dropping the minority vertices from the core can only enlarge the set of satellite choices. Under the pure majority measure at one let $S_0$ denote the number of selected core vertices. For a whole interval of possible counts $a\le s\le b$, set $A=C(1-a/P)^k$. The total expected contribution from this interval, normalized as above, is at most
\[
 \Pr(S_0\le b)\sum_{u=5}^{b}\binom Pu A^u.                            \tag{3}
\]
Indeed at a fixed majority set the minority choices of size $u$ are at most $\binom Pu$, and (1) bounds the success probability whenever both sides can coexist. The pure law has generating function equal to the product of the group polynomials $\sum_i\binom ti W_t(i,0)x^i/Z_t$. Hence for any $0<x\le1$,
$\Pr(S_0\le b)\le x^{-b}\mathbb E x^{S_0}$.

The sum in (3) is bounded by either of
\[
 y^{-b}(1+y A)^P \quad(0<y\le1),\qquad
 (PA)^5 2^{\lceil 3PA/2\rceil}/120.
\]
The first uses $u\le b$. The second follows from the exponential series and $e<2^{3/2}$. The verifier rounds $A$ up to the next dyadic grid point and uses the smaller bound, with $y=\min(1,b/((P-b)A))$ when $b<P$, otherwise $y=1$. Its bins cover the whole range, with endpoints in thousandths of $P$ given by
\[
 0,25,50,75,100,125,150,200,250,300,350,375,390,400,410,420,1000.
\]
Use the ceiling of each lower endpoint and floor of the upper endpoint. Repetition at an integer endpoint only increases an upper bound. The $x$ values in the script are positive multiples of $1/64$ at most one. They need not be optimal. The normalized generating functions for individual groups are rounded upward before exponentiation.

The resulting upper bounds in billionths of the corresponding pure mass are as follows.

\begin{center}\small\begin{tabular}{lrrrrr}\hline
 Majority & $u=1$ & $u=2$ & $u=3$ & $u=4$ & $u\ge5$ \\
 left & 28,460,532 & 433,883 & 4,721 & 42 & 230,173 \\
 right & 5,283,719 & 15,215 & 32 & 1 & 230,016 \\
\hline\end{tabular}\end{center}

Multiplying the second line by the upper enclosure of $R(1)/L(1)$ and adding the first gives
$\mathbb E H(1)/L(1)<35/1000$. By Markov and the disconnection estimate some connected graph has $H(1)/L(1)<36/1000$, since $35/36+1/1000<1$.

\section{From a total bound to individual terms}

For any core assignment reveal each satellite's category as in \S{}4 of Part III. The free-bit counts in these categories form a multiset
\[
 \{d-b\}\ \uplus\ \{0,\ldots,d-q-1\}\
 \uplus\ \begin{cases}\{0,\ldots,t-q-1\},&b=0,\\
 \varnothing,&b=1.\end{cases}
\]
Here $b$ again denotes a blocking bit in the satellite rule, $q$ the count blocking special vertices, and an empty range contributes nothing. A category of size $f$ free bits has weight $2^f$. In every case $t=6,20$, $b=0,1$, $0\le q\le t$, the script checks
\[
 \sum_f 2^f(6/5)^{d-f}\le(8/5)\sum_f2^f.
\]
By conditional independence and Markov, except with probability at most $(25/27)^B$ for $B=r(m+n)=1548$, there are at least $(d-3)B=27864$ free fair bits. Since
\[
 (25/27)^B+2^{-27864}\binom{27864}{13932}<1/205,
\]
every mixed coefficient is at most $H(1)/205$.

Finally the same downward-rounded polynomial convolution as in \S{}5 of Part III encloses the coefficients of $L+R$ by accounting for total rounding loss. We have $E(1)/L(1)\le2^{-80}$. In units of $L(1)$ the two specified outer terms are at least $44499460/10^{10}$ and the middle term at most $43075796/10^{10}$, including the mixed upper bound $36/(1000\cdot205)$. These rational inequalities prove the theorem.

\clearpage
\fancyhead[L]{\footnotesize\sffamily\color{mute}REFERENCES}
\phantomsection\addcontentsline{toc}{part}{References}
{\Large\bfseries\color{ink}References\par}
\medskip
\refentry{[BK]}{A. Bhattacharyya and J. Kahn. \href{https://arxiv.org/abs/1301.1752}{A bipartite graph with non-unimodal independent set sequence}. arXiv:1301.1752.}
\refentry{[G]}{D. Galvin. \href{https://arxiv.org/abs/1110.3760}{The independent set sequence of regular bipartite graphs}. arXiv:1110.3760.}
\refentry{[EP]}{Evidence Press. \href{https://evidencepress.org/releases/bounded-degree-domination-peaks/}{Peaks of domination polynomials at bounded degree}. See Theorem 2.1, Corollaries 2.4--2.5 and the third project on independent sets.}
\refentry{[GSV1]}{A. Galanis, D. \v{S}tefankovi\v{c} and E. Vigoda. \href{https://arxiv.org/abs/2004.09238}{The complexity of approximating averages on bounded-degree graphs}. arXiv:2004.09238.}
\refentry{[GSV2]}{A. Galanis, D. \v{S}tefankovi\v{c} and E. Vigoda. \href{https://doi.org/10.4230/LIPIcs.ICALP.2022.63}{Approximating observables is as hard as counting}. ICALP 2022, article 63. See Theorem 19.}
\refentry{[R]}{N. Ruozzi. \href{https://arxiv.org/abs/1202.6035}{The Bethe partition function of log-supermodular graphical models}. arXiv:1202.6035. See Section 2.2 and Corollary 4.2.}
\refentry{[W]}{D. Weitz. \href{https://www.drorweitz.com/ac/pubs/ind_from_tree.pdf}{Counting independent sets up to the tree threshold}. STOC 2006.}
\refentry{[PR]}{H. Peters and G. Regts. \href{https://arxiv.org/abs/1701.08049}{On a conjecture of Sokal concerning roots of the independence polynomial}. arXiv:1701.08049, Theorem 1.1.}
\refentry{[JPSS]}{V. Jain, W. Perkins, A. Sah and M. Sawhney. \href{https://arxiv.org/abs/2108.01161}{Approximate counting and sampling via local central limit theorems}. arXiv:2108.01161.}
\refentry{[F]}{W. Li, K. Vallier and T. Zhang. \href{https://arxiv.org/abs/2610.07943}{Unimodality of forest independence polynomials}. arXiv:2610.07943.}
\refentry{}{V. E. Levit. \href{https://arxiv.org/abs/2610.22098}{Barrier log-concavity of large forests}. arXiv:2610.22098.}
\refentry{}{E. X. Fang, J. Lu, E. Nevo, Y. Yao and H. Zheng. \href{https://arxiv.org/abs/2609.20961}{Unimodality of independence polynomials for sufficiently large forests}. arXiv:2609.20961.}
\end{document}